\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Symmetry, ordered words and arithmetic at scalar saturation of multiplication tensors},pdfauthor={An Ju}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\overline{\mathbb F}}
\newcommand{\Orr}{\mathcal O}
\newcommand{\Kf}{\mathcal K}
\newcommand{\Qb}{\underline{\mathrm Q}_{\rm geom}}
\newcommand{\Qo}{\mathrm Q}
\newcommand{\D}{\mathsf D}
\newcommand{\Cay}{\mathcal C}

\newcommand{\diag}{\operatorname{diag}}

\title{Symmetry, ordered words and arithmetic\\ at scalar saturation of multiplication tensors}
\author{An Ju}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the scalar-budget boundary of higher ordered multiplication tensors of split local algebras. Write $r=ba$ and $k=(b+1)a$, where the radical has $(r+1)$st power zero and tangent space of dimension $b$. An ordinary restriction of width $b+1$ is impossible for a single such algebra. A row-polarized Cayley transfer forces an analogous geometric obstruction when the top product is cyclically invariant, even with arbitrary poles in the restriction maps. In contrast, for every $b\ge3$, $a\ge1$ and every field the full free truncated word algebra has ordinary subrank $b$ and geometric border subrank $b+1$. We construct explicit Laurent degenerations by alphabet enlargement and block stretching. Arbitrary products of these free factors still have a strict ordinary--border gap. We also give sufficient frequency-support obstructions and an exact multinomial Cayley value ideal for commutative full truncations; they imply exact product additivity in their stated arithmetic and support regimes. The proofs distinguish actual restrictions and geometric closure from polynomial capacity and from asymptotic subrank.
\end{abstract}

\section{Framework and principal results}
Let $\F$ be a field. For a finite-dimensional unital associative algebra $A$ let $T_{A,k}\in A\otimes(A^*)^{\otimes k}$ denote its ordered $k$-input multiplication tensor, with output first. A restriction applies separate linear maps in all modes. Write
\[
 \D_{K,n}=\sum_{h=1}^n e_h^{\otimes K},\qquad K=k+1.
\]
The ordinary subrank $\Qo_\F(T)$ is the maximum width $n$ of an actual restriction to $\D_{K,n}$ over $\F$. The geometric border subrank $\Qb(T)$ uses the Zariski closure of actual restrictions over an algebraic closure of $\F$. These are not asymptotic invariants. Multiplication of a product algebra has tensor equal to the direct sum of the component tensors.

Fix integers $b,a\ge1$ and put
\[
       q=b+1,\qquad r=ba,\qquad k=qa.
\]
Throughout Sections 2--5 consider a product $A=\prod_{c=1}^m A_c$ with
\[
 A_c=\F 1_c\oplus J_c,\qquad J_c^{r+1}=0,\qquad
 \dim_\F(J_c/J_c^2)=b,
\]
where $J_c$ is a two-sided ideal. No grading or commutativity is required unless stated. The top map
$\mu_{c,r}:(J_c/J_c^2)^r\to J_c^r$ is the ordered product of representatives; it is well-defined since changing any representative by $J_c^2$ forces a product in $J_c^{r+1}$. Set $N=mq$.

\begin{theorem}[Scalar saturation and symmetry]\label{thm:main}
Under these assumptions,
\[
 \Qo_\F(T_{A,k})\le N-1,\qquad \Qb(T_{A,k})\le N.
\]
If every $\mu_{c,r}$ is invariant under cyclic rotation of its $r$ arguments, then $\Qb(T_{A,k})\le N-1$ as well. More generally, the top input-slot symmetry described in Theorem~\ref{thm:orbit} gives a weighted incidence obstruction at width $N$. These conclusions do not determine the intermediate widths $mb+1,\ldots,N-1$ for arbitrary products.
\end{theorem}

\begin{theorem}[Ordered free words]\label{thm:free}
For $b\ge3$, let
\[
      A_{b,a}^{\rm free}=\F\langle x_1,\ldots,x_b\rangle/
          (\text{words of length}>r).
\]
Then
\[
 \Qo_\F(T_{A_{b,a}^{\rm free},k})=b,\qquad
 \Qb(T_{A_{b,a}^{\rm free},k})=b+1
\]
in every characteristic. For $m$ identical factors,
\[
 bm\le \Qo_\F(T^{\oplus m})\le m(b+1)-1,\qquad
 \Qb(T^{\oplus m})=m(b+1).
\]
The geometric lower bound is attained by explicit integer-exponent Laurent maps, uniformly in $b$ and $a$.
\end{theorem}

In contrast, the commutative full truncation has both single-factor values $b$. Identifying only cyclic rotations of words in the highest degree of the free truncation likewise gives both values $b$, despite retaining every mixed top frequency and, in suitable parameters, a non-symmetric top map. We will also show exact product values $bm$ from a support exclusion or a characteristic-dependent multinomial condition (Theorems~\ref{thm:frequency} and \ref{thm:multi}). These results separate three questions: whether a particular Cayley polynomial can be nonzero, whether a diagonal is a geometric limit, and whether it is an actual restriction.

\paragraph{Relation to earlier work.}
Subrank, degeneration and combinatorial weight methods are classical \cite{strassen}. Biaggi--Chang--Draisma--Rupniewski \cite[Thm.~4, \S7(3)]{bcdr} already show strict ordinary--border gaps for generic three-way tensors and discuss one-parameter subgroup subrank gaps. Higher structure tensors of algebras are studied by Chang--Gesmundo--Zuiddam \cite[\S1.1 and \S\S3--5]{cgz}, including local commutative, matrix, and triangular examples; their monogenic truncation and geometric-rank separations are prior. The Cayley polynomial and its minor/covariance formulas are known \cite{ay,ganz}, and scalar even Hankel coefficient evaluations are classical \cite{lt}. We use these tools at the specified scalar-saturation boundary, with a new order-sensitive actual construction, an orbit transfer obstruction and an exact multinomial value ideal. We do not claim general subrank additivity, a first ordinary--border gap, or exhaustive priority. Shitov's ordinary-versus-symmetric restriction example \cite{shitov} concerns a different gap; no general symmetrization of maps is assumed here.

\section{Scalar allocation and the exact top mask}
\subsection{A fixed-first polynomial}
For a width-$n$ tensor with output first and $k$ input modes, put
\begin{equation}\label{eq:c}
 \Cay(T)=\sum_{\sigma_1,\ldots,\sigma_k\in S_n}
    \left(\prod_{j=1}^k\operatorname{sgn}(\sigma_j)\right)
    \prod_{h=1}^n T_{h,\sigma_1(h),\ldots,\sigma_k(h)}.
\end{equation}
This is the fixed-first Cayley polynomial \cite{ay}, in either parity of $k+1$. It is separately linear in the output rows, alternating in the usual determinant sense in each input mode, and $\Cay(\D_{k+1,n})=1$. In particular, square input maps $B_j$ multiply it by $\prod_j\det B_j$ over every commutative ring: expanding the transformed entries and summing along one input permutation gives precisely its usual determinant. No division by a factorial is made; in odd order the output need not be alternating.

In a pure-term expansion of $\Cay$ after arbitrary restrictions, each selected collection of $n$ source terms must use distinct source basis types in each input mode (otherwise its corresponding determinant has repeated columns). This follows by expanding the product over output rows and grouping the independent input permutations as determinants. This common-column mechanism is classical \cite{ay,ganz}.

\subsection{Forced scalar allocations}
A product of at least $r+1$ radical factors is zero, even interspersed with arbitrary elements of $A$, since the common radical $J=\prod_c J_c$ is a two-sided ideal. Let the source scalar subspace be spanned by the $m$ factor units. In mode $j$, let $S_j$ be the span of the images of their scalar dual columns under an input map. Its dimension is at most $m$.

For a geometric restriction to a diagonal, we can work with actual Laurent maps over $\Kf=\E((z))$ whose tensor $Y$ is integral over $\Orr=\E[[z]]$ and reduces to that diagonal. To recall curve selection, compactify the affine space of map coefficients in projective space and take the graph closure over the target. Its projection is proper, so a point exists over a target in the closure. Choose an algebraic curve through this point meeting the dense actual graph, normalize, and complete at a point above it. The uniformizer gives the Laurent maps and the integral target coordinates. This needs no boundedness of the individual maps and no preferred unramified parameter.

The saturated scalar lattice $L_j=S_j\cap\Orr^n$ is a free direct summand of $\Orr^n$: its quotient is torsion-free over the DVR. Thus its reduction $S_j^0$ has dimension $\dim_{\Kf}S_j\le m$, and reduction of its annihilator gives precisely the annihilator of $S_j^0$. If $e_h\notin S_j^0$, select an integral covector annihilating the actual scalar span but nonzero at $h$ in the residue. If this is possible at $r+1$ distinct slots, contract all those slots. It kills the source tensor by the radical condition, but its reduction on the diagonal has a nonzero coefficient at the uncontracted output label $h$. This is impossible. Therefore each $h$ belongs to $S_j^0$ as a coordinate axis in at least $a=k-r$ slots. The same argument for an ordinary restriction takes $S_j^0=S_j$ over $\F$.

A subspace of dimension at most $m$ contains at most $m$ distinct coordinate axes. Hence any diagonal width $n$ satisfies
\begin{equation}\label{eq:count}
        n a\le \sum_{j=1}^k \#\{h:e_h\in S_j^0\}
             \le km = Na .
\end{equation}
This proves the geometric upper $N$. At equality $n=N$, every $S_j^0$ is exactly a coordinate $m$-plane on a subset $H_j$ of labels, and each label belongs to exactly $a$ of these subsets.

\subsection{An exact tensor mask at full width}
Assume now this full width and normalize the actual scalar spans to the coordinate planes $H_j$. In the Laurent case, the projection of $L_j$ onto $\Orr^{H_j}$ is an isomorphism (it is one modulo $z$). Thus $L_j$ is the graph of an integral map into the coordinate complement which is zero modulo $z$. Subtracting that graph by a regular block triangular coordinate change congruent to the identity aligns the actual scalar span with $\Kf^{H_j}$ without changing the diagonal residue. The ordinary case is already aligned.

Choose a basis of $A$ consisting of the $m$ units, $mb$ representatives of the factor tangent spaces, and a basis of $J^2$. The low input coordinate space has dimension $N$. Construct its fixed top tensor $U$ with output $J^r$: a low-type word gets the ordered product if it uses exactly $a$ scalar and $r$ first-radical types, otherwise zero. In particular mixed-factor words vanish.

Form each square low matrix $\widetilde B_j$ from the aligned map by retaining its scalar columns, deleting higher-radical columns, and setting its first-radical entries in rows $H_j$ to zero. Let $Z$ be the tensor obtained from $Y$ by retaining precisely entries with
\[
        \#\{j:h_j\in H_j\}=a
\]
in their input labels $(h_j)$, setting all others to zero. Then
\begin{equation}\label{eq:mask}
        Z=(L|_{J^r},\widetilde B_1,\ldots,\widetilde B_k)\cdot U.
\end{equation}
In each retained entry the $r$ other slots are radical inputs. Adding a radical at a scalar-designated slot or using a second-radical contribution in any of the $r$ slots kills the product. So this entry is exactly the top product of the scalar parts and the first-radical representatives; for a nonretained entry the right side is zero by its low block form. This proves the equality of entire tensors, not only of selected minors. The mask preserves every diagonal label because each belongs to precisely $a$ planes. Thus $Z=\D_{k+1,N}$ in the ordinary case or $Z\in\Orr^{N^{k+1}}$ with that residue in the geometric case.

By \eqref{eq:c} and square input covariance, $\Cay(Z)\ne0$ forces all $\widetilde B_j$ invertible over their field. Each therefore carries the low scalar and first-radical summands isomorphically onto $H_j$ and its complement, respectively. If $P$ is the source projector onto its $m$ scalar dual types along the other low types, then
\begin{equation}\label{eq:projector}
        \widetilde B_jP\widetilde B_j^{-1}=\Pi_{H_j},
\end{equation}
the exact target coordinate projector. The low matrices need not have bounded inverses.

\begin{proof}[Ordinary part of Theorem~\ref{thm:main}]
At full width suppose the actual diagonal exists. Fix output label $h$. Choose $a$ slots among the $r\ge a$ slots not containing $h$ in $H_j$. Let the input label range over the scalar-block labels in these chosen slots and over the radical-block labels in the others. Every tuple gives zero in output row $h$ since at least one input label is not $h$. By \eqref{eq:mask} and invertible low blocks, the output functional on $J^r$ annihilates all top ordered products of those scalar and radical spaces. In particular use the same factor unit $1_c$ in each scalar slot and arbitrary classes in $J_c/J_c^2$ in every other slot. The resulting products span every factor's top image; removing units preserves the order of the remaining arguments. The actual $h$-diagonal top product is in the sum of these images, since mixed-factor contributions vanish. Its output coefficient is therefore zero, contradiction. This proves the ordinary upper without a symmetry assumption, over every field. Larger widths restrict further to width $N$.
\end{proof}

\section{Symmetry transfer by one output row}\label{sec:transfer}
\begin{lemma}[Row-polarized transfer]\label{lem:transfer}
Let a source $U$ have $k$ equal width-$n$ input modes and be invariant under a group $G$ of permutations of those modes. Suppose
$Z=(L,B_1,\ldots,B_k)\cdot U$ has diagonal residue $\D_{k+1,n}$ over $\Orr$, with $B_j\in\mathrm{GL}_n(\Kf)$. For any common source endomorphism $P$, if both conjugates $Q_j=B_jPB_j^{-1}$ and $Q_t=B_tPB_t^{-1}$ are integral and $j,t$ belong to the same $G$-orbit, then
\[
                  \diag(Q_j(0))=\diag(Q_t(0)).
\]
No boundedness of $B_j$ or $B_t$ is required.
\end{lemma}
\begin{proof}
Replace ONLY output row $h$ of a tensor $T$ by that row with an input action $X$ in slot $j$. Write $F_{j,h,T}(X)$ for the Cayley value after the replacement. It is polynomial in $T$ and linear in $X$ by the row-linearity of \eqref{eq:c}. At the diagonal,
\[
             F_{j,h,\D}(X)=X_{hh},
\]
since every other output row forces the corresponding fixed coordinate in each input permutation, leaving only the identity permutations.

Absorb $L$ into $T=(L,I,\ldots,I)\cdot U$. It preserves input-slot symmetry. For square maps, row replacement and determinant covariance give
\[
       F_{j,h,Z}(X)=
        \Big(\prod_i\det B_i\Big)F_{j,h,T}(B_j^{-1}XB_j).
\]
The fixed-first sum \eqref{eq:c} is invariant under permutations of the input slots: reindex the tuple $(\sigma_1,\ldots,\sigma_k)$, with no additional sign, at either parity. Thus
$F_{j,h,T}(P)=F_{t,h,T}(P)$ for $j,t$ in the same orbit. Applying the covariance to $Q_j,Q_t$ makes the two corresponding values on $Z$ equal exactly over $\Kf$. They are integral since the conjugates and $Z$ are integral. Reduction gives $(Q_j(0))_{hh}=(Q_t(0))_{hh}$ for all $h$. This does not require division by the Cayley value or a factorial.
\end{proof}

\begin{theorem}[Orbit incidence at full saturation]\label{thm:orbit}
If the fixed low top tensor $U$ of Section~2 has input-slot permutation group $G$, attainment of the full width $N$ geometrically requires $m$-element label subsets $H_{\mathcal V}$ for all slot orbits $\mathcal V$ such that
\begin{equation}\label{eq:orbit}
        \sum_{\mathcal V:h\in H_{\mathcal V}}|\mathcal V|=a
                    \quad\text{for every target label }h.
\end{equation}
In particular an orbit of size greater than $a$ excludes width $N$.
\end{theorem}
\begin{proof}
Use \eqref{eq:mask}, \eqref{eq:projector} and Lemma~\ref{lem:transfer}. The diagonal entries of the integral projectors are 0 or 1, so their coordinatewise equality forces the sets $H_j$ to coincide within a common orbit in every characteristic. The incidence equality is then the exact scalar count already proved. An orbit larger than $a$ by itself gives more than $a$ incidences for each label in its nonempty subset, contradiction.
\end{proof}

If each factor's top map $\mu_{c,r}$ is cyclically invariant, $U$ is invariant under a $k$-cycle of input slots: deleting the units before and after rotation gives either the same radical sequence or its cyclic rotation in the sole nonzero factor. In particular that symmetry is transitive, and $k>a$. This proves the geometric symmetry part of Theorem~\ref{thm:main}, including the fully symmetric and commutative cases.

\begin{remark}[Why boundedness of individual maps is not needed]
For a transposition there is also a two-slice proof. With $M=B_sB_t^{-1}$, symmetry yields $AM^T=MA^T$ for every contracted matrix $A$ in these slots. Fixed contractions $A_0,A_d$ reduce to $I$ and $\diag(d)$; hence $P_sM=MP_t$ with $P_s=A_dA_0^{-1}$ and $P_t=A_d^T A_0^{-T}$, both integral. Conjugate projectors obey $Q_s M=M Q_t$, whence $\operatorname{tr}(Q_sP_s)=\operatorname{tr}(Q_tP_t)$; choosing $d=e_h$ proves equality of diagonal entries. The row-polarized proof needs no individual transpositions and no slice inverse. Neither proof applies by inserting arbitrary one-sided inverses for rectangular maps below full saturation.
\end{remark}

\section{Ordered word degenerations}
\subsection{Four-label certificate}
Take $b=3,q=4,a=1$, with generators $x,y,z$ and labels $0,1,2,3$ (the unit is denoted $1$). Each row $j$ of the following left table is an input slot, and column $h$ is the source low element selected by target label $h$. The right table gives its integer weight $w_{j,h}$.
\[
\begin{array}{c|cccc@{\qquad\qquad}c|rrrr}
 j\backslash h&0&1&2&3&j\backslash h&0&1&2&3\\\hline
 0&1&x&y&z&0&-2&-7&0&-2\\
 1&y&1&x&z&1&1&0&-4&0\\
 2&y&z&1&x&2&0&0&1&-1\\
 3&x&y&z&1&3&0&-1&-2&0
\end{array}
\]
Take each actual input row to be the indicated basis element times $t^{w_{j,h}}$, killing higher word types. Its diagonal words are
\[
 W_0=yyx,\quad W_1=xzy,\quad W_2=yxz,\quad W_3=zzx.
\]
The output rows select their respective ordered word coefficients. For any one of these words and any specified unit slot $s$, there is exactly one input tuple producing it: use the unit label at slot $s$, and in order the unique labels of its radical letters in other slots. The table lists ALL possible nonzero input tuples selected by the four output rows and their raw exponent costs $C_{h,s}$:
\begin{center}
\begin{tabular}{c|rrrr}
 & $s=0$ & $s=1$ & $s=2$ & $s=3$\\\hline
 $h=0$&$0000/-1$&$2100/0$&$2020/2$&$2033/0$\\
 $h=1$&$0211/-7$&$1111/-8$&$1321/-7$&$1303/-7$\\
 $h=2$&$0032/-4$&$2132/-3$&$2222/-5$&$2213/-4$\\
 $h=3$&$0310/-2$&$3110/-2$&$3320/-1$&$3333/-3$
\end{tabular}
\end{center}
Multiply output row $h$ by $t^{-C_{h,h}}$. Subtracting each diagonal cost in its row gives the margin matrix
\[
 \begin{pmatrix}0&1&3&1\\1&0&1&1\\1&2&0&1\\1&1&2&0\end{pmatrix}.
\]
Other input tuples either produce a different word or a different length (including zero above top), hence have zero selected output. Every nonzero entry has coefficient one. Thus the whole restricted tensor is polynomial and specializes to $\D_{5,4}$, over any field.

\subsection{Enlarge the alphabet}
Suppose there are $q$ slots and labels with $q-1$ radical types, each slot bijective on the low types with the unit at its own label, distinct diagonal ordered words $W_h$ of length $q-1$, and integer weights satisfying
\begin{equation}\label{eq:margin}
       C_{h,s}>C_{h,h}\quad(s\ne h),
\end{equation}
where $C_{h,s}$ is the cost of producing $W_h$ with its unit in slot $s$. We construct the same property for $q+1$. Double the old weights, denoting these again by $w$ and $C$, so all their strict margins are at least two. Add generator $v$, label $q$ and slot $q$. In each old slot $j$, keep old assignments and give new label $q$ the type $v$ of weight $-L_j$. In the new slot give its own label the unit of weight 0, and give the old labels the $q$ radical generators bijectively, writing $g_h$ for their types and $V_h$ for their weights. Choose $h_*=0$ to receive $v$ (so $h_*\ne q-1$); all others receive old generators.

The new diagonal words are $W_hg_h$ for old $h$ and $v^q$ for the new label. They are distinct. For each old word with its unit in an old slot, its strict margins are unchanged. For an old word with $h\ne h_*$ whose unit is instead in the new slot, let $A_h$ be the cost of carrying $W_hg_h$ through the old slots (all old radical types). Set
\[
       V_h=A_h-C_{h,h}-1;
\]
the competing margin is exactly one. For $h_*$, choosing its unit in the new slot uses the old word prefix in the first $q-1$ old slots and $v$ in their last slot, so its competing cost is
$C_{h_*,q-1}-w_{q-1,q-1}-L_{q-1}$.
Choose
\[
        L_{q-1}=0,\quad D=w_{q-1,q-1}-1,\quad V_{h_*}=-D.
\]
Its competing margin is then $C_{h_*,q-1}-C_{h_*,h_*}-1\ge1$.
For the new word $v^q$, the own diagonal cost is $-\sum_j L_j$. Its margin with unit in old slot $s$ is
\[
        L_s+w_{s,s}+V_{h_*}=L_s+w_{s,s}-D.
\]
At $s=q-1$ this equals one, and at all other $s$ set $L_s=\max(0,D-w_{s,s}+1)$. These choices do not affect any old competing margins (the only new-generator cost in an old missing-new tuple was the last slot already fixed). Thus \eqref{eq:margin} is preserved, with integer weights. Induction supplies the certificate for all $q\ge4$.

\subsection{Stretch every block}
Take the certificate for $q=b+1$, and repeat each of its slots $a$ times consecutively. Replace every output word letter by $a$ consecutive copies of that letter. Kill higher input types, and normalize output row $h$ by $t^{-aC_{h,h}}$. Any surviving input tuple for this stretched word has exactly $a$ unit positions, and their precise subset determines its unique radical labels by following the ordered word.

Let $n_s$ count the unit positions in block $s$, with $\sum_s n_s=a$, and let $u_j=\sum_{s\le j}n_s$, $u_{-1}=0$. Before block $j$, the number of consumed radical letters is $ja-u_{j-1}$. Thus its remaining radical positions require $u_{j-1}$ copies of the previous base word letter and $a-u_j$ copies of the current letter (with nonexistent first/last parts zero); its $n_j$ units use the assigned unit weight. The formula remains valid for repeated letters, since their equal costs add. Equivalently these are exactly the counts from summing the base schedules with unit at $s$, weighted by $n_s$. Therefore the normalized cost is
\begin{equation}\label{eq:stretch}
             \sum_s n_s(C_{h,s}-C_{h,h}).
\end{equation}
By \eqref{eq:margin}, this is nonnegative, and zero only when all $a$ units lie in block $h$. In that case every position of block $h$ is its unit, and every other block uses precisely the generator of the base diagonal $h$, so every input label equals $h$. Thus the zero exponent entries are exactly the unit diagonal, each with coefficient one. Every other selected entry vanishes at zero. This proves the explicit degeneration in every characteristic, using actual mode maps over $\F((t))$ and a resulting tensor polynomial in $t$.

\begin{proof}[Proof of Theorem~\ref{thm:free}]
The free truncation has the stated split radical structure. The ordinary upper for one factor and the product upper follow from Theorem~\ref{thm:main}. Actual pure-power selectors give the lower $b$ per factor (described also in Section~6). Theorem~\ref{thm:main} gives the border upper $m(b+1)$, while the explicit degeneration just proved attains it by disjoint blocks with a common parameter $t$. This proves the exact single-factor values and the asserted strict gap for all products.
\end{proof}

\subsection{A schedule obstruction and descent}\label{sec:schedules}
The following is a restricted, support-level criterion, not a converse theorem for arbitrary border subrank. Fix a low type table in each of $k=qa$ slots, bijective between $q$ target labels and the unit plus $b$ generators, with each label assigned the unit in exactly $a$ slots $S_h$. Assume the diagonal ordered words $W_h$ are distinct and the output admits a selector for exactly these ordered word products, killing all other words of length $\le r$. For a monomial quotient this holds whenever the selected words survive independently. A competitor producing $W_h$ is specified by a set $I$ of exactly $a$ unit positions, since the radical labels are then uniquely determined. Let $v_{h,I}\in\mathbb Z^{kq}$ be its incidence vector in the input-slot/label table (one 1 per slot).

\begin{proposition}
For the specified monomial Laurent maps (one coefficient $t^{w_{j,h}}$ per table entry and output normalization at the diagonal word), degeneration to the diagonal is possible if and only if there is no nonzero collection of nonnegative integers $\lambda_{h,I}$, over competitors $I\ne S_h$, with
\[
     \sum_{h,I\ne S_h}\lambda_{h,I}
                   (v_{h,I}-v_{h,S_h})=0.
\]
\end{proposition}
\begin{proof}
The actual off-diagonal entries have exactly the exponent margins $w\cdot(v_{h,I}-v_{h,S_h})$. They must all be strictly positive; there are no coefficient cancellations since the word selectors and input table are coordinate maps. Gordan's classical theorem of the alternative \cite{gordan} says that this finite strict linear system is feasible over $\mathbb R$ exactly when its row vectors have no nonzero nonnegative real dependence. A feasible strict system with integer rows admits rational weights by openness and hence integer weights after positive scaling. Conversely a real nonnegative dependence may be restricted to its positive support; the rational kernel there is dense, so it has a nonzero rational positive vector on that support, and clearing denominators yields integer coefficients. This proves the criterion. It is only a criterion for the specified table and word selectors.
\end{proof}
In particular the free-word degeneration descends unchanged to any top monomial quotient retaining its selected ordered words. If the pure powers also survive (independent of mixed words), the ordinary lower is preserved. This is a concrete positive mechanism complementary to the frequency obstructions below.
\section{Frequency support and exact arithmetic capacity}\label{sec:arith}
\subsection{From local Cayley vanishing to product bounds}
Returning to \eqref{eq:c}, any local Cayley value of side $\ell$ for an algebra whose radical has $(r+1)$st power zero requires
\begin{equation}\label{eq:budget}
                 k(\ell-1)\le \ell r.
\end{equation}
Indeed each input determinant needs distinct basis types among selected source terms, so at most one unit and at least $\ell-1$ radicals per slot; each term has at most $r$ radicals. With $k=(b+1)a,r=ba$, this excludes every $\ell>b+1$. At $\ell=q=b+1$ equality holds: all $q$ selected terms must have exactly $r$ radicals, and each slot uses exactly one unit. Such terms only use first-radical types: a $J^2$ factor amongst $r$ radicals kills the product. There are exactly $b$ first-radical types under the tangent-space hypotheses of Section~1, so all low types occur once per slot. For the graded cases below the same conclusion follows directly by positive degree: at equality all radical factors must have degree one, regardless of any extra higher-degree indecomposables.

The following direct sum rule is useful. If every actual restriction of factor $c$ has zero Cayley value in all widths exceeding $b_c$ (including after field extension), then the geometric border subrank of the direct sum is at most $\sum_c b_c$. Indeed expand the fixed-first polynomial on the sum by assigning each output row to one component. In each input permutation the columns assigned to each component form disjoint sets of corresponding sizes. Partitioning the permutations by these sets and ordering each set produces shuffle signs times the local permutation sums, hence products of component Cayley minors. A minor is itself an actual restriction on the chosen output and input label subsets. If the total width exceeds $\sum b_c$, at least one component minor is too large, so every product is zero. This is the classical minor-summation mechanism \cite[Prop.~3.9, Lem.~4.1 and odd-order extension]{ay}, or directly the stated fixed-first expansion. Polynomial vanishing persists on the geometric restriction closure and $\Cay(\D)=1$. Nonzero Cayley values alone, by contrast, do not imply a diagonal restriction or degeneration.

\subsection{Integer top frequency exclusion}
Consider a graded split local algebra $A=\bigoplus_{d=0}^{r}A_d$ with $A_0=\F1$ and $\dim A_1=b$. Choose its degree-one basis $x_1,\ldots,x_b$, assume degrees above $r$ vanish, and retain all distinctions of ordered products. Define
\[
 \mathcal S_A=\{\operatorname{freq}(w): |w|=r,
       \ w\text{ is a nonzero ordered product of the }x_g\}
          \subset\mathbb N^b .
\]
Here frequencies count letters of individually nonzero basis-word products, not the support of a linear combination after applying maps. Assume the existence of an output selector sending the pure powers $x_g^r$ to $e_g$ and all other length-$r$ words and lower degrees to zero (in particular pure powers must be separable from mixed products).

\begin{theorem}[Top frequency capacity]\label{thm:frequency}
If
\[
                k\,\mathbf 1\notin q\,\mathcal S_A,
\]
where the right side is the $q$-fold integer Minkowski sum allowing repetition, then all actual Cayley values of width greater than $b$ vanish. Arbitrary products of such factors at a common input order, even with different parameters satisfying their respective hypotheses, have both ordinary and geometric border subrank equal to the sum of their $b$ values.
\end{theorem}
\begin{proof}
Only the equality width $q$ in \eqref{eq:budget} needs attention. At that width each input determinant needs all low types once; every radical factor must have degree one. Across the $q$ selected words each generator therefore occurs exactly $k$ times. If the top products are all nonzero, their frequencies would sum to $k\mathbf 1$, contrary to the hypothesis. The local value vanishes before any output coefficients or signs are evaluated. The direct sum rule just proved gives the product upper. The pure-power selector supplies an actual $\D_{k+1,b}$ in each factor, as stated in Section~6, and disjoint component maps give the opposite bound.
\end{proof}
For example partition the $b$ generators into at least two nonempty groups of sizes $b_i$. In an orthogonal macrobranch algebra (unitize the mutually zero-cross-product radical branches, each a full free or polynomial truncation of degree $r$), a nonzero length-$r$ word uses one group. At equality the number $n_i$ of words in group $i$ must satisfy $n_i r=k b_i$, or $n_i=(b+1)b_i/b$, impossible for $0<b_i<b$. This argument only needs the TOP support property: kill just the cross-group words of length $r$ in the full free or polynomial truncation, leaving all shorter cross-group words alive, and the same proof applies.

There are also fully mixed top examples. Choose an integer $d\ge2$ with $d\mid r$ but $d\nmid k$. In the full truncation kill only length-$r$ words whose counts are not all divisible by $d$. This is a homogeneous monomial ideal (all positive-degree multiples of the extra relations already vanish). All shorter words and all pure powers survive, as do mixed top words such as $x_1^d x_2^{r-d}$ when $r\ge2d$. Yet the sumset lies in $d\mathbb Z^b$ and cannot contain $k\mathbf1$. These are arbitrary-field positive counterpoints to the free ordered degeneration. There is no claimed converse to the sumset exclusion.

\subsection{Exact multinomial value ideal}
For the full commutative polynomial truncation, a different arithmetic obstruction works without missing top support. Let $R$ be a commutative ring with identity, $A=\bigoplus_{d=0}^r A_d$ a commutative graded $R$-algebra with all homogeneous pieces finite free, $A_0=R1$, $A_1$ free with basis $x_1,\ldots,x_b$, and higher degrees zero. Define
\[
                  M=\frac{(qa)!}{(a!)^q}\in\mathbb Z.
\]
This is an integer multinomial, not division in $R$.

For width $q$, write $B_j$ for the square block of the actual input map on unit and degree-one dual types, and let $\ell_i:A\to R$ be the output row $i$. Let $Z=(z_{ig})$ be a formal $q\times q$ matrix with column indices $g=0,1,\ldots,b$, row indices $i=1,\ldots,q$, and $\Delta_i$ the unsigned minor deleting row $i$ and column 0. Put
\[
 P=\prod_{i=1}^q\Delta_i^a,\quad
 \epsilon=(-1)^{a q(q-1)/2},\quad
 c_\alpha=\left[\prod_{i,g\ge1}z_{ig}^{\alpha_{ig}}\right]P,
\]
for vectors $\alpha_i\in\mathbb N^b$ with $|\alpha_i|=r$. Let $p_{\alpha_i}=x^{\alpha_i}\in A_r$.

\begin{theorem}[Boundary multinomial ideal]\label{thm:multi}
For any actual maps as above, their Cayley value at width $q$ is
\begin{equation}\label{eq:multi}
 \epsilon M\left(\prod_j\det B_j\right)
             \sum_\alpha c_\alpha\prod_i\ell_i(p_{\alpha_i}).
\end{equation}
In the COMPLETE polynomial truncation $R[x_1,\ldots,x_b]/(\text{degree}>r)$, the ideal generated by all such values is exactly $MR$, and an actual coordinate restriction has value $\epsilon M$. Hence over a field of characteristic $p>0$ dividing $M$, both ordinary and geometric border subrank equal $mb$ for $m$ identical factors of this full truncation, including $b$ for one factor. More generally the sum of the $b$ values is attained for arbitrary full truncations sharing the input order and individually satisfying the divisibility condition.
\end{theorem}
\begin{proof}
The equality budget \eqref{eq:budget} means that only low input types, with exactly $a$ unit occurrences in each selected term, can contribute. Use square input covariance to factor $\prod_j\det B_j$. With those input maps now identity, each tuple of input permutations in the fixed-first sum selects a row frequency table. Commutativity makes the row product depend only on its frequencies $\alpha_i$. The weighted sum of signs for each frequency table is the coefficient of $\prod_i z_{i0}^a\prod_{i,g\ge1}z_{ig}^{\alpha_{ig}}$ in $\det(Z)^k$, since each of the $k$ determinant expansions records exactly one input permutation with the same sign. Expand along the unit column:
\[
 \det Z=\sum_i(-1)^{i+1}z_{i0}\Delta_i,
 \qquad
 \left[\prod_i z_{i0}^a\right]\det(Z)^k
       =\epsilon M\prod_i\Delta_i^a.
\]
The sign uses $a\sum_i(i+1)=a q(q+3)/2$, differing from the exponent in $\epsilon$ by $2aq$. This is an integer polynomial identity before evaluation in $R$ and proves \eqref{eq:multi} without dividing by any ring element.

For the full polynomial truncation all degree-$r$ monomials are independent. In row-major lex order of the $z_{ig}$ for $g\ge1$, every $\Delta_i$ has leading coefficient $+1$ on its order-preserving matching. Thus $P$ has leading monomial coefficient $+1$, with row $i$ exponents $a(i-1)$ at column $i-1$ if $i>1$ and $a(q-i)$ at column $i$ if $i<q$, zero elsewhere. Each row has degree $r$. Choose the output coordinate rows for those very monomials and all identity low input maps. This isolates exactly the coefficient $+1$, attaining $\epsilon M$. The rows are distinct for $b\ge2$; for $b=1$ the first-slot repeated row is allowed since $k=2a$ and total order is odd. Combined with \eqref{eq:multi}, the value ideal is exactly $MR$.

If $p\mid M$ all actual width-$q$ values vanish after field extension, and larger widths already vanish by \eqref{eq:budget}. The product rule supplies the geometric upper $mb$, and the pure powers give the actual ordinary lower $mb$. This proves the product assertion. The proof of the integer coefficient identity works even in zero-divisor rings; its geometric consequences are stated only over fields.
\end{proof}

For an analogous monomial quotient retaining a specified subset $S$ of top monomials and all lower degrees, the exact width-$q$ value ideal from \eqref{eq:multi} is $M(c_\alpha:\alpha_i\in S\ \forall i)R$, by choosing the corresponding output rows. The frequency exclusion is one possible reason every such coefficient is zero, but membership in the sumset is not sufficient: determinant signs may cancel. No exact all-field value-set equality for an arbitrary ideal is claimed.

The characteristic condition has the explicit carry interpretation
\[
          v_p(M)=\frac{q s_p(a)-s_p(qa)}{p-1},
\]
where $s_p$ denotes base-$p$ digit sum, by the factorial valuation formula. Thus $p\mid M$ precisely when adding $q$ copies of $a$ causes a carry. Every prime $p\le q$ divides $M$ for every $a\ge1$, using the least nonzero digit of $a$; for $p>q$ the progression $a\equiv\lceil p/q\rceil\pmod p$ gives infinitely many $a$. If $p\nmid M$ the nonzero coordinate value does NOT imply any width-$q$ diagonal. In fact the previous symmetry theorem still excludes it for a SINGLE commutative factor even in characteristic zero. Classical scalar Hankel extremal coefficients and the Dyson computation are treated in \cite[\S3.3]{lt}; the present identity instead uses unit-column extraction for arbitrary output rows and the exact multioutput ideal. Ordered noncommutative word products cannot in general be grouped by their frequencies as in \eqref{eq:multi}.

\section{Comparisons and limitations}
For any graded model with independent pure-power top coordinates separated from mixed top words, the ordinary lower $b$ is elementary: allocate disjoint size-$a$ slot sets $S_g$ to $b$ labels, send the unit to $e_g$ only on $S_g$ and $x_g^*$ to $e_g$ only on its complement, kill other input types, and select only $x_g^r$ in output label $g$. Every surviving output uses $r$ copies of its generator at precisely the complementary slots and the unique unit label in its allocation. Hence there is exactly one unit diagonal term per label.

An instructive comparison is the free truncation with additional relations $w-\rho(w)$ for every length-$r$ word, where $\rho$ rotates one letter to the end. These relations generate an ideal only in the top degree, since multiplication by positive-degree words already kills it. Lower words survive independently, and the top basis consists of cyclic word orbits (necklaces), over every field. Every top word remains a nonzero basis image, with independent pure powers and no mixed word identified with a pure one. This is a genuinely noncommutative model for $r\ge3$, since $xy$ and $yx$ survive independently below top. Its top product is cyclically invariant but need not be fully symmetric: $x^{r-2}yz$ and $x^{r-2}zy$ for $b\ge3,r\ge3$, or $x^{r-2}y^2$ and $x^{r-3}yxy$ for $b=2,r\ge4$, represent distinct necklaces. Theorem~\ref{thm:orbit} and the pure-power selector give single-factor ordinary and border subrank both $b$. The fully free model has the SAME full frequency support but geometric value $b+1$ for $b\ge3$ by Theorem~\ref{thm:free}. Thus actual order-identifying relations and slot symmetry matter, not only integer top frequencies. The complete commutative polynomial truncation has both single-factor values $b$; Theorem~\ref{thm:multi} supplies a stronger product equality in its specified positive characteristics.

For the complete free or commutative truncation and the top-only monomial quotients from Section~\ref{sec:arith}, the zero-product variety of $k$ inputs has codimension $r+1$ over the algebraic closure. To see this, stratify inputs by $s$ zero scalar parts and their first nonzero positive degrees $v_i$ (value $r+1$ for a zero input). Unit leading parts are nonzero scalars. If $D=\sum_i v_i<r$, the leading homogeneous product survives and is nonzero in the underlying polynomial or free associative domain. Each degree layer through $r$ has at least $b$ independent pure powers, so the stratum codimension is at least $s+b(D-s)$. For $b\ge2$ this is at least $r+1$ if $D\ge r$ and $s<r$, or if $s>r$, or if $s=r<D$. In the remaining stratum $s=D=r$ all radical leading parts have degree one; the coefficient of a surviving pure top word is the product of its generator coefficients and the nonzero unit scalars, a nonzero polynomial, so the zero subvariety costs at least one more dimension. The same proof works for the necklace top quotient since the pure-power coefficient is independent of all mixed necklaces. If $b=1$, all the indicated full truncations have nonzero leading product whenever $D\le r$, so their valuation codimension bound is immediate. Imposing $r+1$ nonunit inputs suffices for zero and gives the opposite bound. This computes the higher-order geometric rank as the zero-product codimension for these models; known geometric-rank separations \cite{cgz,kmz} are not claimed new. The product zero loci factor and their codimensions add. In particular this geometric rank can grow without bound at fixed $b$ while the computed subranks above remain bounded.

The results do not assert exact ordinary product value $mb$ in Theorem~\ref{thm:free}, arbitrary-product equality for the cyclic or characteristic-zero commutative cases, or any general converse to frequency exclusion or permutation symmetry. Below full scalar saturation the low maps can be rectangular and the scalar-plane incidence equality can fail; the actual conjugate projector proof then does not apply. The inequality theorem in Section~\ref{sec:schedules} characterizes specified monomial Laurent maps only, not arbitrary border degenerations. These are written mathematical proofs with reproducible exact examples, not claims of human peer review or end-to-end formal verification.

\section*{Research direction and use of generative AI}
An Ju set the research direction and selected the problem area.
OpenAI's ChatGPT and Codex tools were used extensively for literature
searches, formulation of the results, development of proofs,
drafting, and revision. The mathematical arguments and text were
generated primarily by AI. Separate AI-assisted checks are not
human peer review or formal proof verification.

\end{document}